\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Power Saving for Isosceles-Free Grids},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\D}{\mathcal D}
\newcommand{\freq}{\widehat\Gamma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\av}{\mathbb E}
\newcommand{\disk}{\mathcal B}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\step}[1]{\textit{#1.}\enspace}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\greenpaper}{\href{https://people.maths.ox.ac.uk/greenbj/papers/open-problems.pdf}{\emph{100 open problems}}}
\title{A Power Saving for Isosceles-Free Grids}
\author{Samuel Korsky}
\date{December 12, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We prove that a subset of the $n\times n$ integer grid containing no isosceles triangle of positive area has size $O(n^{1.99})$, giving a power saving in a problem suggested by Erd\H{o}s in 1973.
\end{abstract}

\section{Introduction}
\label{sec:intro}

For a positive integer $n$, write $I_n=\{0,1,\ldots,n-1\}$. A set $E\subset I_n^2$ is \emph{isosceles-free} if, from each point of $E$, the distances to all the other points of $E$ are distinct. Three equally spaced points on a line are forbidden, since the middle point is equidistant from the other two.

Let $F(n)$ denote the largest size of an isosceles-free subset of $I_n^2$, and let $F_+(n)$ denote the corresponding maximum when we forbid only isosceles triangles of positive area.

\begin{theorem}\label{thm:main}
We have
\[
F(n)\le F_+(n)\ll n^{1.99}.
\]
\end{theorem}

In 1973, Erd\H{o}s~\cite[p.~120]{erdos} attributed to Riddell the following question. Given $m$ points in the plane, how many can one always select without determining an isosceles triangle? Erd\H{o}s expected an upper bound of the form $m^{1-c}$ for some $c>0$ and singled out the square lattice as a possible extremal example. He suggested that a method he had used with Guy might give a linear lower bound in the $n\times n$ grid, and guessed that it might even be possible to select $n^{1+c}$ points for some $c>0$.

Wu~\cite[Section~6]{wu} studied the positive-area version on rectangular grids. In 2019 Ellenberg~\cite{ellenberg} asked whether $F(n)$ could be as large as $n^{2-\eps}$ for arbitrarily small $\eps>0$. His question arose from the problem of ordinal embedding, in which one tries to reconstruct a configuration of points from comparisons of distances. Ellenberg and Jain~\cite[p.~10]{ellenbergjain} asked for such a set with the additional property that its complement contains no large square. At the end of his discussion of Problem~20 in \emph{100 open problems}, Green~\cite[p.~13]{green} records Ellenberg's grid question and credits Zachary Chase for bringing it to his attention. Theorem~\ref{thm:main} rules out the proposed size for every fixed $0<\eps<1/100$, even without the condition on empty squares.

A single row gives $F_+(n)\ge n$. For $F(n)$, a subset of a row is isosceles-free precisely when it contains no nonconstant three-term arithmetic progression. Behrend's construction~\cite{behrend} therefore gives $F(n)\ge n\exp(-C\sqrt{\log n})$ for some absolute $C$ and all sufficiently large $n$.

By choosing points at random from the whole grid and deleting vertices of surviving triangles, Charton, Ellenberg, Wagner and Williamson~\cite[Appendix~A]{patternboost} obtained $F(n)\gg n/\sqrt{\log n}$. Song~\cite{song} improved this to $F(n)\gg n\sqrt{\log\log n/\log n}$ by sparse hypergraph colouring. In a recent preprint~\cite{korsky}, the author proved $F(n)\gg n$ by placing smaller isosceles-free sets in suitable residue classes. The construction uses a second modulus to exclude equally spaced triples. It remains open whether $F(n)/n$ is unbounded.

The observation about rows also gives an upper bound. Applying the theorem of Bloom and Sisask~\cite{bloom} to each row gives $F(n)\ll n^2\exp(-c(\log n)^{1/9})$. In Section~4.1 of \emph{PatternBoost}, Charton et al.~\cite{patternboost} noted this estimate and singled out the problem of proving $F(n)\le n^{1.99}$. Croot, Mao, Pohoata, Sheffer and Yip~\cite[Theorem~1.4]{croot} subsequently proved that for some absolute $c>0$,
\[
F(n)\ll n^2\exp\!\left(-c\frac{\log n}{\log\log n}\right).
\]
Their more general sieve~\cite[Theorem~1.5]{croot} gives the same bound for $F_+(n)$ with a possible change in $c$. Indeed, if $E$ contains no isosceles triangle of positive area, any circle centred at a point of $E$ contains at most two points of $E$, and if there are two they are antipodal. Thus each positive squared distance occurs on at most $2|E|$ ordered pairs. One can apply their theorem with $Q(x,y)=x^2+y^2$ and $B=2|E|$.

Theorem~\ref{thm:main} gives the power saving suggested by Erd\H{o}s for the square grid. For Riddell's planar problem, Croot et al.~\cite[(18)]{croot} announced a power saving, and Lee, Pohoata and Zhu~\cite[Corollary~3]{lpz} gave a construction using a Minkowski grid from a number field. Here one can simply take any $m$ points of $I_{\lceil\sqrt m\rceil}^2$. Every subset of these points containing no isosceles triangle of positive area has size $O(m^{199/200})$.

In a comment on Ellenberg's question, Bukh~\cite{ellenberg} suggested counting triples with two equal distances by Fourier analysis. We use the triangles
\[
x-az,\qquad x+az,\qquad x+bJz,\qquad J(z_1,z_2)=(-z_2,z_1).
\]
The first two points form the base and the third lies on its perpendicular bisector. We choose $(a,b)$ and $z$ independently, each as the difference of two random lattice points in a disk. Taking differences will let us use the same mean square estimate twice.

We will see that only frequencies close to rational points matter. For these frequencies we can replace a random lattice point in a disk by two independent choices, a residue class and a point in the corresponding real disk. In the real disks, given the lengths of $(a,b)$ and $z$, the two directions from the apex to the ends of the base are independent and uniform. For the residue classes a determinant identity lets us group frequencies by a common label. Together these observations give a sum of squares from which we can keep just the zero frequency.

\section{Counting triangles}

Suppose $E\subset I_n^2$ contains no isosceles triangle of positive area. We may assume $n$ is large and $E$ is nonempty. View $E$ as a subset of $\Gamma=(\Z/10n\Z)^2$ and put $f=\ind_E$, $\delta=|E|/|\Gamma|$. Write $\disk_M=\{y\in\Z^2:|y|\le M\}$, where $|\cdot|$ denotes Euclidean length. Take $x$ uniform on $\Gamma$ and let
\[
(a,b)=p_1-p_2,\qquad z=z_1-z_2,
\]
where the $p_i$ are uniform on $\disk_{n^{11/24}}$, the $z_i$ are uniform on $\disk_{n^{13/24}}$ and all five choices are independent. Consider the count
\begin{equation}\label{count}
T=\av\left[f(x-az)f(x+az)f(x+bJz)\right].
\end{equation}
Differences between the three arguments have length at most $8n$. Thus if the three points belong to $E$, their differences agree with those in $I_n^2$, since the latter have coordinates of absolute value less than $n$. The two sides from the apex are equal and the area is $|ab|\,|z|^2$. Only $a=0$, $b=0$ or $z=0$ can contribute. Each row or column of $\disk_{n^{11/24}}$ contains $O(n^{11/24})$ points, so averaging one factor over $x$ gives
\begin{equation}\label{upper}
T\ll\delta(n^{-11/24}+n^{-13/12})\ll\delta n^{-11/24}.
\end{equation}

Write $e(t)=\exp(2\pi\mathrm i t)$ and $c_\theta=\av_x\left[f(x)e(-x\cdot\theta)\right]$ for $\theta\in\freq=(\frac1{10n}\Z/\Z)^2$. Then $c_0=\delta$ and $\sum_\theta |c_\theta|^2=\delta$. Taking frequencies $-\theta,\eta$ at the base forces frequency $\theta-\eta$ at the apex when we average over $x$. Thus by Fourier inversion,
\begin{equation}\label{fourier}
T=\sum_{\theta,\eta}\overline{c_\theta}c_\eta c_{\theta-\eta}K(\theta,\eta),\qquad K(\theta,\eta)=\av\left[e\big(az\cdot(\theta+\eta)+bJz\cdot(\theta-\eta)\big)\right].
\end{equation}

Our goal is to show that $T\ge\delta^3-n^{-1/48+o(1)}\delta$. We will use the same estimate to restrict the frequency at the apex and then the two frequencies at the base.

\subsection*{An estimate along lines}

For $1\le X\le n^{1/8}$ let $\D_X$ consist of the frequencies $\lambda$ of the form
\[
\lambda=\gamma+w/n\pmod 1,\qquad \ord\gamma\le X,\qquad \norm{w}\le X,
\]
where $\ord\gamma$ is the least positive integer $q$ with $q\gamma=0$ in $(\Q/\Z)^2$ and $\norm{w}=\max(|w_1|,|w_2|)$. The representation is unique since distinct centres are separated by at least $1/X^2$ and $2X^3<n$.

To bound the contribution from outside $\D_X$ we estimate
\[
B(\lambda)=n^{-11/8}\av_z\left[\sum_{i\in\Z}\left|\sum_{k:(i,k)\in\disk_{n^{11/24}}} e(kz\cdot\lambda)\right|^2\right].
\]

Write $\|t\|$ for distance to $\Z^2$ in the maximum norm. Expanding the square gives
\begin{equation}\label{line}
B(\lambda)\ll n^{-11/24}\sum_{|h|\le2n^{11/24}}\left|\av_z\left[e(hz\cdot\lambda)\right]\right|\ll n^{-11/24}\sum_{|h|\le2n^{11/24}}(1+n^{13/24}\|h\lambda\|)^{-2}.
\end{equation}
Indeed, each difference $h$ occurs $O(n^{11/12})$ times. The average in $z$ is a squared modulus since $z=z_1-z_2$. Summing a geometric progression along each row or column of $\disk_{n^{13/24}}$, using the coordinate furthest from an integer, gives the second inequality.

The term $h=0$ and the terms with $\|h\lambda\|\ge1/(5n^{11/24})$ contribute $O(n^{-11/24}+(n^{11/24}/n^{13/24})^2)=O(n^{-1/6})$. Fix a representative of $\lambda$. For the remaining $h$ choose $k\in\Z^2$ with $\norm{h\lambda-k}<1/(5n^{11/24})$. All fractions $k/h$ coincide, since $\norm{h'k-hk'}\le4/5$. Write their common value as $\gamma$, put $q=\ord\gamma$ modulo one and set $w=n(\lambda-\gamma)$. Then $q\mid h$ and $n^{13/24}\|h\lambda\|=|h|\norm{w}/n^{11/24}$. Summing over the nonzero multiples of $q$ in \eqref{line} gives
\begin{equation}\label{decay}
B(\lambda)\ll n^{-1/6}+\frac1{q(1+\norm{w})}.
\end{equation}
Indeed there are $O(n^{11/24}/q)$ multiples, and comparison with an integral also gives $O\bigl(\frac{n^{11/24}}{q\norm{w}}\bigr)$ for their weighted sum when $w\ne0$. If there is no fraction, the first term suffices. In particular $B(\lambda)\ll1/X$ outside $\D_X$.

\subsection*{Keeping the relevant frequencies}

Put $\psi(w)=\prod_{i=1}^2(1-|w_i|)_+$, where $t_+=\max(t,0)$. Set $m(\lambda)=\psi(w/n^{1/24})$ on $\D_{n^{1/24}}$ and zero elsewhere. By \eqref{decay},
\[
(1-m(\lambda))^2B(\lambda)\ll n^{-1/24},
\]
since $1-m(\lambda)\ll\norm{w}/n^{1/24}$ if the fraction above has $q,\norm{w}\le n^{1/24}$, and otherwise $B(\lambda)\ll n^{-1/24}$.

We may insert $m(\theta-\eta)$ in \eqref{fourier} at a cost $O(\delta n^{-1/48})$. To see this, let $g$ have Fourier coefficients $(1-m(\lambda))c_\lambda$. The error is \eqref{count} with $g$ at the apex. Fix $p_2=(i',k')$ and write $p_1=(i,k)$. The base factors do not depend on $k$ and their product has mean square at most $\delta$ in $x$. Cauchy--Schwarz in $x,z,i$ and Parseval in $x$ bound the squared error conditional on $p_2$ by a constant times
\[
\delta n^{-11/8}\av_{x,z}\left[\sum_i\left|\sum_{k:(i,k)\in\disk_{n^{11/24}}}g(x+(k-k')Jz)\right|^2\right]
=\delta\sum_\lambda |c_\lambda|^2(1-m(\lambda))^2B(\lambda)\ll\delta^2 n^{-1/24}.
\]
Here $Jz$ has the same distribution as $z$, and summing over $i$ gives $O(n^{11/24}/|\disk_{n^{11/24}}|^2)=O(n^{-11/8})$.

Averaging over $p_1,p_2$ in $K$ gives a squared modulus. Cauchy--Schwarz in $k$, leaving the sum in $i$ inside the square, gives $K(\theta,\eta)\ll B(\theta+\eta)$.

Let $S$ consist of the frequencies $\theta=\alpha+u/n$ with $\ord\alpha\le2n^{1/6}$ and $\norm u\le n^{1/8}$. Again the representation is unique by spacing. If $\theta-\eta\in\D_{n^{1/24}}$ and $\theta+\eta\in\D_{n^{1/8}}$, then $\theta,\eta\in S$ by taking half the sum and half the difference. The factor two in $2n^{1/6}$ allows for division by two on the torus. Thus if $m(\theta-\eta)\ne0$ and either base frequency lies outside $S$, then $K(\theta,\eta)\ll n^{-1/8}$ by \eqref{decay}.

Changing $K$ by $O(n^{-1/8})$ on all pairs with $\theta-\eta\in\D_{n^{1/24}}$ costs $O(\delta n^{-1/48})$. Indeed $|\D_{n^{1/24}}|\ll n^{5/24}$ since there are at most $\sum_{q\le n^{1/24}}q^2$ centres and $O(n^{1/12})$ frequencies per centre. Hence
\begin{equation}\label{budget}
n^{-1/8}\sum_{\lambda\in\D_{n^{1/24}}}|c_\lambda|\sum_\eta|c_{\eta+\lambda}c_\eta|\le n^{-1/8}|\D_{n^{1/24}}|^{1/2}\delta^{3/2}\ll\delta n^{-1/48}.
\end{equation}
We may thus restrict both frequencies to $S$. Write $\theta=\alpha+u/n$ and $\eta=\beta+v/n$, and put
\[
r=\ord\alpha,\qquad s=\ord\beta,\qquad q=\ord(\alpha-\beta),\qquad \ell=\lcm(r,s).
\]

\section{A sum of squares}

If $\theta-\eta\in\D_{n^{1/24}}$, its centre must be $\alpha-\beta$, since distinct candidates are separated by at least $1/(\ell n^{1/24})$ and $3n^{-7/8}<1/(\ell n^{1/24})$. Thus $m(\theta-\eta)=\ind_{q\le n^{1/24}}\psi((u-v)/n^{1/24})$.

When $m(\theta-\eta)\ne0$ we have $\ell\le rq\le2n^{5/24}$ since $rq\beta=0$ modulo one. In \eqref{fourier} the phase from $\alpha,\beta$ depends only on the residues of $p_1,p_2,z_1,z_2$ modulo $\ell$. The phase from $u,v$ depends on their positions scaled to the unit disk. We may take these residues and positions to be independent and uniform, at a cost of $O(n^{-1/8})$ in $K$.

Indeed, tile the plane by half-open squares of side $\ell$ with corners in $\ell\Z^2$. For a disk of radius $M=n^{11/24}$ or $n^{13/24}$, the boundary squares account for a fraction $O(\ell/M)$ of both the area and the lattice points. Each interior square contains one point of each residue. Moving a point within its square changes the phase from $u,v$ by $O(n^{1/8}\ell/M)=O(n^{-1/8})$ since $n^{11/24}n^{13/24}=n$. Apply this to each of the four points in turn.

This gives $K(\theta,\eta)=C(u,v)D(\alpha,\beta)+O(n^{-1/8})$. Both factors can be described using Gram matrices, that is, matrices of inner products.

\step{The continuous factor} Let $(a,b)$ and $y$ now be independent copies of the difference of two independent uniform points in the unit disk. Then
\[
C(u,v)=\av\left[e\big(u\cdot(ay+bJy)-v\cdot(-ay+bJy)\big)\right].
\]
This is nonnegative since averaging over $(a,b)$ gives a squared modulus. Given $|y|$ and $\sqrt{a^2+b^2}$, the vectors $ay+bJy$ and $-ay+bJy$ are independent uniform points on the same circle. Indeed, if $t,\phi$ are the independent uniform angles of $y,(a,b)$, the new angles are $t+\phi$ and $t-\phi+\pi$ modulo $2\pi$. Given the first, $\phi$ is still uniform, so the second is uniform too. The conditional expectation therefore has the form $h(u)\overline{h(v)}$, proving the claim.

\step{The residue classes} Here $a,b$ and $z$ are independent and uniform modulo $\ell$. Write $P=qJ(\alpha-\beta)$, taking representatives of $\alpha,\beta$ in $[0,1)^2$. Averaging over $z$ gives
\[
D(\alpha,\beta)=\Pr\big(a(\alpha+\beta)=bP/q\bmod1\big).
\]
Since $\gcd(P_1,P_2,q)=1$, the multiples of $P$ modulo $q$ are precisely the vectors $Y$ with $\det(Y,P)=0\bmod q$. Indeed, by B\'ezout's identity we can complete $P$ to a basis modulo $q$ with determinant one. Since $q\mid\ell$, for fixed $a$ the probability is $1/q$ if $qa(\alpha+\beta)$ is integral and $\det(qa(\alpha+\beta),P)$ is divisible by $q$, and zero otherwise.

Put $j=qa$. Since $\det(\alpha+\beta,P)=q(|\alpha|^2-|\beta|^2)$, the two tests together with $q\mid j$ are equivalent to
\begin{equation}\label{label}
2j\alpha=2j\beta=0,\qquad (j\alpha,j|\alpha|^2)=(j\beta,j|\beta|^2)\pmod 1.
\end{equation}
Let $\Delta_j(\alpha,\beta)$ be the indicator of \eqref{label}. It has period $q\ell$ by the two tests above. Its average over a period is $D$, since $q\mid j$ with probability $1/q$ and then $j/q$ is uniform modulo $\ell$. We can therefore average over $1\le j\le n$ with error $O(q\ell/n)=O(n^{-3/4})$.

For each $j$, $\Delta_j$ is a Gram matrix. Assign zero to $\alpha$ if $2j\alpha\ne0$, and otherwise the unit vector indexed by its label in \eqref{label}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $W_j(\theta,\eta)=\Delta_j(\alpha,\beta)C(u,v)\psi((u-v)/n^{1/24})$. The last factor is the overlap of two unit squares translated by $u/n^{1/24},v/n^{1/24}$, hence is a Gram matrix of indicators. Products of Gram matrices taken entry by entry are Gram matrices by tensoring the vectors. Thus $W_j$ is a Gram matrix with entries in $[0,1]$ and $W_j(0,0)=1$. By \eqref{budget} we have
\begin{equation}\label{main}
T=\av_{1\le j\le n}\left[\sum_{\theta,\eta\in S}\overline{c_\theta}c_\eta c_{\theta-\eta}W_j(\theta,\eta)\ind_{q\le n^{1/24}}\right]+O(\delta n^{-1/48}).
\end{equation}

For any Gram matrix $W$ on $S$ with diagonal at most one, write $W(\theta,\eta)=w_\theta^*w_\eta$. Then
\[
\sum_{\theta,\eta\in S}\overline{c_\theta}c_\eta c_{\theta-\eta}W(\theta,\eta)=\av_x\left[f(x)\left\|\sum_{\theta\in S}c_\theta e(x\cdot\theta)w_\theta\right\|^2\right].
\]
For $W=W_j$, Cauchy--Schwarz with weight $f$ bounds the right side below by
\[
\frac1\delta\left\|\sum_{\theta\in S}|c_\theta|^2w_\theta\right\|^2\ge\frac{|c_0|^4}{\delta}=\delta^3,
\]
where we kept only the $(0,0)$ term since all entries of $W_j$ are nonnegative.

For any such $W$, restricting $\theta,\eta$ to denominators $r,s$ gives a sum of absolute value at most $\sqrt{E_rE_s}$, where $E_r=\sum_{\theta\in S:\,\ord\alpha=r}|c_\theta|^2$. Indeed the square becomes an inner product of two sums. Apply Cauchy--Schwarz, use $f\le1$ and then apply Parseval.

We estimate the cost of adding the terms with $q>n^{1/24}$ in \eqref{main}. By \eqref{label} we need only $r,s\mid2j$ and $q\mid j$. For fixed $r,s$ and each $h>n^{1/24}$ dividing both $j$ and $\ell$ we have
\[
\ind_{q=h}=\sum_{t\mid h}\mu(h/t)\ind_{t\alpha=t\beta}
\]
by M\"obius inversion. Each indicator on the right is a Gram matrix with diagonal one, so the upper bound applies term by term. Since $rs\ge h>n^{1/24}$, we have $2\sqrt{E_rE_s}\le(rE_r+sE_s)/n^{1/48}$. There are $n^{o(1)}$ choices of $r,s,h,t$ by the divisor bound, so the error for this $j$ is at most
\[
n^{-1/48+o(1)}\sum_{r\mid 2j}rE_r.
\]
Each $r$ divides $2j$ for at most a fraction $2/r$ of the choices of $j$. As $\sum_r E_r\le\delta$, the average error is at most $n^{-1/48+o(1)}\delta$.

Combining \eqref{upper} and \eqref{main} gives $\delta^3\le n^{-1/48+o(1)}\delta$. Consequently
\[
|E|=100n^2\delta\le n^{2-1/96+o(1)}=O(n^{1.99}).\qedhere
\]
\end{proof}

\begin{remark}
GPT Astra was able to push the arguments here to prove that $F_+(n)\ll_\eps n^{16/9+\eps}$ for every $\eps>0$, but the resulting manuscript is quite technical. Thus we chose to present the simpler power saving argument here.
\end{remark}

\end{document}